\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\pdftrailerid{}

\newtheorem{theorem}{Theorem}
\newcommand{\step}[1]{P(#1)}
\newcommand{\N}{\mathbb N}
\title{Exact exceptions for sums of eight and nine binary cubes}
\author{Baris Ari\\[2pt]\small Independent Researcher $\cdot$ BarisLabs}
\date{22 December 2026}
\hypersetup{pdftitle={Exact exceptions for sums of eight and nine binary cubes},
  pdfauthor={Baris Ari}}

\begin{document}
\maketitle

\begin{abstract}
Exactly $26\,778$ nonnegative integers are exceptions to representation by
at most eight binary cubes, and the largest is $1\,076\,424$. At most nine
cubes leave $4\,921$ exceptions, the largest being $147\,615$, proving a
conjecture of Rajasekaran, Shallit and Smith, later stated by Kane, Sanna
and Shallit. Grouping the summands by block length
reduces the unbounded part to three linear equations with two carries.
Rounding within the solution space and checking a finite cover give the
same eight-term bound at every sufficiently large scale. Lean checks both
the cover and the finite exception counts.
\end{abstract}

A positive \emph{binary cube} is obtained by writing a binary block beginning
with $1$ three times. For example, the block $10$ gives $(101010)_2=42$.
With $Y=2^j$, $j\ge1$, these cubes are exactly
\[
 a\step{Y},\qquad \step{Y}=1+Y+Y^2,\qquad Y/2\le a<Y,\quad a\in\N.
\]
Write $S_b$ for the nonnegative integers representable by at most $b$ such
cubes, with repetition and the empty sum allowed. Allowing zero as an
additional cube gives the same sets and permits padding to exactly $b$ terms.

\begin{theorem}\label{thm:main}
The complements of $S_8$ and $S_9$ in $\N=\{0,1,2,\ldots\}$ have sizes
$26\,778$ and $4\,921$ and greatest elements $1\,076\,424$ and $147\,615$,
respectively.
\end{theorem}

Rajasekaran, Shallit and Smith stated the nine-term threshold and count in
Conjecture~25 \cite{RSS}. Kane, Sanna and Shallit restated them in
Conjecture~5.1 and proved that a bounded number of binary cubes suffices for
all sufficiently large integers \cite{KSS,KSSpreprint}. Both works report a
check through $2^{27}$. We count both sets on a common
initial interval, bridge to the large scales with overlapping intervals,
and use one eight-term construction for both infinite tails. Seven is the
optimal eventual bound \cite{Waring}. The exact count and greatest
exception for seven terms are outside this result.

\section{The finite counts and the connection to large scales}

Let $Q$ be the finite set of positive cubes with block length at most seven.
Set $B_0=1$ and obtain $B_{j+1}$ by taking the bitwise OR of $B_j$ and all
its shifts $B_j\ll q$ for $q\in Q$. Induction on $j$ shows that bit $n$ of
$B_j$ is set exactly when $n$ is a sum of at most $j$ elements of $Q$.
For a fixed block radix $Y$, the shifts by $a\step{Y}$ can be grouped by
building all shifts by $0,\step{Y},\ldots,(Y/2-1)\step{Y}$ through doubling,
and then shifting by $(Y/2)\step{Y}$.

Put $M=1\,076\,425$. The smallest cube from a block of length at least
eight is $128\step{256}=8\,421\,504>M$. The low $M$ bits of $B_j$ thus
record membership in $S_j$ throughout $[0,M)$. Complementing those bits
gives the counts and top set-bit indices in Theorem~\ref{thm:main}.
In particular $[147\,616,M)\subseteq S_9$.

The bits of $B_8$ certify $[M,8\,594\,498)\subseteq S_8$. To reach
$2496\cdot64^3=654\,311\,424$ we extend this interval. Let $F$ be the set
encoded by $B_{8-r}$ and write $p=\step Y$. Each row of the table gives an
interval $[\ell,u)$ contained in $F+\{0,p,\ldots,(2^e-1)p\}$. Intervals
denote sets of integers when used in sumsets. In the starred row augment
$F$ by the sums of one cube $a\step{256}$, $128\le a<160$, and an integer
encoded by $B_3$.
\[
\begin{array}{rrrrr}
\toprule
Y & r & e & \ell & u\\
\midrule
256 & 1 & 3 & 152393 & 7177250\\
256 & 2 & 3 & 1232840 & 5080099\\
256 & 4 & 5 & 1880480 & 4090243\\
512 & 1 & 2 & 160469 & 7363662\\
512 & 2 & 2 & 1232756 & 5266511\\
512 & 3 & 2 & 1485270 & 3169360\\
512 & 4^{*} & 5 & 12124735 & 18494292\\
1024 & 1 & 1 & 1198291 & 7546948\\
\bottomrule
\end{array}
\]
In every row, $u-\ell\ge p$ and $w=r(Y/2-1)-(2^e-1)\ge0$.
Translate the certified interval by $(rY/2+q)p$ for $q=0,\ldots,w$.
A term $ap$ from the original widening, with $0\le a<2^e$, now contributes
$(rY/2+q+a)p$. Its coefficient is between $rY/2$ and $r(Y-1)$, so it is
a sum of $r$ integers in $[Y/2,Y-1]$. The translates meet or overlap,
giving the entire interval
$[\ell+(rY/2)p,\,u+(rY/2+w)p)$ in $S_8$. The eight resulting intervals
overlap consecutively, starting within the interval certified by $B_8$ and
extending to $1\,080\,239\,170$ (exclusive).

\section{Three moment equations for the unbounded range}

We use the Vandermonde coordinates of Kane, Sanna and Shallit
\cite[\S3.2]{KSSpreprint} with exact carries and a fixed budget.
For $n\ge2496\cdot64^3$, choose a power of two $X\ge64$ such that
$2496X^3\le n<19968X^3$. These ranges adjoin because doubling $X$ multiplies
$X^3$ by eight. Write $n=l+Xm+X^2h$ where $0\le l,m<X$ and
$2496X\le h<19968X$. We use $r_d$ cubes of radix $dX$ and write $y_d$ for
the sum of their blocks. The integer block sums are exactly
\begin{equation}\label{eq:bounds}
 r_ddX/2\le y_d\le r_d(dX-1).
\end{equation}
If $\sum_d r_d\le8$, it is enough to solve the system
\begin{equation}\label{eq:moments}
 \sum_d y_d(1,d,d^2)=(l+Xs,\,m+Xt-s,\,h-t)=(A,B,C)
\end{equation}
for integer $y_d,s,t$ with \eqref{eq:bounds}. Taking the dot product with
$(1,X,X^2)$ cancels the carries and gives $\sum_d y_d\step{dX}=n$.

Choose carries with
\begin{equation}\label{eq:residues}
 s-t\equiv m-h\pmod2,\qquad t+Xs\equiv h-l\pmod3.
\end{equation}
Since $X$ is even, this gives $B\equiv C\pmod2$ and $A\equiv C\pmod3$.
The first three scales $1,2,4$ already give one integral solution of
\eqref{eq:moments} before bounds. Its coefficient at scale $4$ is
$y_4=(C-3B+2A)/6$, followed by $y_2=B-A-3y_4$ and $y_1=A-y_2-y_4$.
Other coefficients at this starting point are zero.

For the following supports the listed vectors form a real basis of the
homogeneous solutions of \eqref{eq:moments}.
\[
\begin{array}{ll}
\toprule
\text{Support} & \text{Basis vectors}\\
\midrule
(1,2,4,8,16) & (-8,14,-7,1,0),\ (0,-8,14,-7,1)\\
(1,2,4,8,32) & (-8,14,-7,1,0),\ (0,-56,90,-35,1)\\
\bottomrule
\end{array}
\]
Each vector has zero moments and the vectors are independent, as seen
in their final coordinates. The rank is three by Vandermonde.
Write any real solution as the integral starting point plus a linear
combination of the displayed basis. Rounding each coefficient of that
combination to the nearest integer preserves the three moments and moves
coordinate $d$ by at most $w_d/2$, where $w_d$ is the sum of the absolute
values of the basis entries at $d$. Thus a real solution with this much
room at both ends in \eqref{eq:bounds} yields an integral solution.

\section{A finite certificate for all large scales}

Put $u=l/X$, $v=m/X$, $z=h/X$ and $x=1/X$. After dividing the tightened
bounds by $X$ the intervals for $y_d/X$ are
\[
 I_d(x)=\bigl[r_dd/2+xw_d/2,\ r_dd-x(r_d+w_d/2)\bigr].
\]
Each chosen interval has positive length at $x=1/64$ and hence on
$[0,1/64]$. The required vector $(u+s,v+t-sx,z-tx)$ must belong to the
Minkowski sum of the segments $I_d(x)(1,d,d^2)$. For distinct $i,j$ in the
support, the functional $(ij,-(i+j),1)$ gives the test
\begin{equation}\label{eq:facets}
 z\in (i+j)(v+t)-ij(u+s)+(t-(i+j)s)x
       +\sum_d(d-i)(d-j)I_d(x).
\end{equation}
These tests suffice. The segment sum is a full-dimensional polytope, and
a facet is supported by a functional vanishing on at least two generating
directions. Indeed maximisation fixes every segment on which the
functional is nonconstant at an endpoint, and a two-dimensional face
requires two independent free segments. Any such pair gives the stated
functional up to scale. Its two inequalities include both signs.

The cover has twelve trees, one for each triple of residues
$((m-h)\bmod2,(h-l)\bmod3,X\bmod3)$, with the last residue either $1$ or $2$.
Each starts at the box $[0,1]^2\times[2496,19968]$ in $(u,v,z)$, and a
node splits its box along one coordinate. Split locations are integer
multiples of $1/128$. A leaf supplies $s,t$, its support, and the $r_d$.
For a leaf box $[u_0,u_1]\times[v_0,v_1]\times[z_0,z_1]$, check the
lower inequality in \eqref{eq:facets} at $(u_0,v_1,z_0)$ and the upper
one at $(u_1,v_0,z_1)$. These are the least favourable corners because
$ij$ and $i+j$ are positive. Each inequality there is affine in $x$,
so it suffices to test the two endpoints $0,1/64$. Equations
\eqref{eq:residues} depend only on the tree's residues. Together with
the interval-width and budget tests this proves the claim on each leaf.
Induction on the splits covers the root, giving $n\in S_8$ for every
$n\ge654\,311\,424$.

The finite bands now give $[M,\infty)\subseteq S_8\subseteq S_9$. Combining
this with the counts and the nine-term coverage below $M$ proves
Theorem~\ref{thm:main}. \hfill$\square$

\newpage
\section*{Reproduction and AI disclosure}

The standalone Lean project stores the twelve trees in \texttt{Cubes/Cert/}.
Of the 16\,917 leaves, 16\,670 use largest scale factor $d=16$ and 247
use $d=32$.
From the project root with Lean 4.36.0 and Lake,
run \texttt{lake build Cubes} and \texttt{lake env lean Audit.lean}.
\texttt{Cubes.Bits}, \texttt{Cubes.Count} and \texttt{Cubes.Bands} verify the
finite part. The formal checker uses explicit linear elimination and
rounding to certify the moment solutions, including the implications of
the facet tests. The search that produced the trees is outside the proof.
\texttt{Cubes.eight} and \texttt{Cubes.nine} give the two exact counts and
maxima. The 15 axiom checks report only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
Lean Doctor was used offline to diagnose Lean build logs during module
conversion. Lean and the axiom audit supplied the proof checks.

Baris Ari directed this work through BarisLabs, his personal research
and open-source initiative exploring how AI agents can be guided,
coordinated and independently checked while contributing to scientific
and open-source communities.
OpenAI Codex agents searched the literature, developed the mathematical
argument and certificates, wrote the Lean formalisation and reproduction
code, and drafted and revised the manuscript. GPT-6.2 Sol agents developed
and polished the Lean proofs. Separate GPT-6.3 Astra review checked the
mathematical statement, selected Lean proof and manuscript, including an
independent arithmetic check of the certificates.


\begin{thebibliography}{9}
\raggedright
\bibitem{RSS}
A. Rajasekaran, J. Shallit and T. Smith,
\emph{Sums of palindromes: an approach via nested-word automata},
author manuscript, 30 June 2017.
See Conjecture~25 and Remark~26 on
\href{https://cs.uwaterloo.ca/~shallit/Papers/main3.pdf\#page=16}{page~16}.

\bibitem{KSS}
D. M. Kane, C. Sanna and J. Shallit,
\emph{Waring's theorem for binary powers},
Combinatorica \textbf{39} (2019), 1335--1350.
\href{https://doi.org/10.1007/s00493-019-3933-3}{doi:10.1007/s00493-019-3933-3}.
See Conjecture~5.1 and Remark~5.2 in the
\href{https://iris.polito.it/retrieve/handle/11583/2819915/e384c431-d4d4-d4b2-e053-9f05fe0a1d67/waring-revision.pdf\#page=13}{revised manuscript}.

\bibitem{KSSpreprint}
D. M. Kane, C. Sanna and J. Shallit,
\emph{Waring's theorem for binary powers},
\href{https://arxiv.org/abs/1801.04483v1}{arXiv:1801.04483v1} (2018).
See Conjecture~16 and Remark~17.

\bibitem{Waring}
B. Ari (research direction),
\emph{The exact Waring order for repeated digit blocks},
\href{https://hexagonmath.org/pdf/2612.06017v1}{Hexagon preprint 2612.06017v1} (2026).
\href{https://github.com/barislabs/math-research/tree/v1.1.0/waring}{BarisLabs, version 1.1.0}.
\end{thebibliography}
\end{document}